\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Training masks, tensor symmetry and sampling depth},
pdfsubject={A graph law for a fitted masked predictor}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\A}{\mathcal A}
\newcommand{\KL}{D_{\rm KL}}

\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\st}{\mathsf S}
\newcommand{\emp}{\mathsf E}
\newcommand{\ff}{\mathsf F}

\newcommand{\hs}{\widehat\theta}
\newcommand{\vset}{\mathcal V}

\newcommand{\risk}{\mathcal R}

\newcommand{\Ham}{\operatorname{Ham}}

\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Training masks, tensor symmetry and sampling depth\par}
\vspace{.52em}
{\large A graph law for a fitted predictor on independent pairs\par}
\vspace{.68em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
Two learners can receive identical multisets of local masked examples
and attain the same risk, yet require different numbers of sequential
rounds to produce one sample. On independent pairs, regrouping examples
across masks realizes any directed graph. For a kernel predictor fitted
by one projected step, a graph closure determines the required query
width at every round budget up to polynomial factors. A child whose
sign is already known can reveal its parents. Three degree-matched
schedules require three rounds, a nearly linear number of rounds, or
superpolynomially many queries. A separate minimum-norm population
fit on individual ternary tokens obeys the same width law for exact
probability queries.
In a tagged variant, permutations of the input alphabet at each vertex
preserve every grouped unfolding spectrum. Two cuts through individual
tokens distinguish the same graphs. The tagged separation persists at
vanishing training excess with fixed noise in every pair and full
support on symbol values. The training mask distribution remains sparse.
All lower bounds concern access through masked predictions. A local
model bypasses the obstruction, and a small dense network experiment
shows why a comparison to one parallel guess can be misleading.
We give a testing bound for noisy scalar measurements and a separate raw-token transformer check. Neither neural experiment establishes a persistent advantage for adaptive querying.
\end{abstract}

\section{What changes when local examples are rearranged?}
This paper gives a separation for a specified fitted predictor.
Its depth cost comes from conjunctions of features, sparse mask
coverage and the need to name useful queries. We do not infer the
depth of a deployed denoiser from the source or its training loss.
Take several disjoint pairs of symbols. The members of a pair agree or disagree according to a fixed sign. A single training word reveals every sign. A predictor can recover them by correlating each target with its visible partner. We ask what an algorithm can recover later, when it has the trained predictor's probabilities but cannot inspect its weights, training words or intermediate activations.

Imagine that, whenever one member of a pair is the target, a second pair is fully visible. The second pair is statistically irrelevant to predicting the first. Nevertheless a predictor that uses conjunctions of visible features may have learned the first relation only in the presence of the second. To elicit that answer the algorithm may need to supply the second relation correctly. Which relations co-occurred is a property of the \emph{training masks}. It is absent from the dependency graph of the source.

We make this example quantitative. The partition into pairs is public. Each training word is presented under a complete list of masks. We preserve the word, the multiset of local masked inputs and labels at each unit, the number of visible tokens, the number of informative labels in each view, the hypothesis space and the optimization step. The strongest comparison also preserves the number of fully observed groups in every view and the number of times each group serves as a parent. The loss cannot distinguish the resulting prediction problems. A sampler can.

\smallhead{Main result.}
A graph on $d$ vertices specifies which other groups are fully visible when each group is predicted. Each vertex carries $r$ unknown signs. For a budget of $t$ rounds, a deterministic calculation on the graph gives an integer $k_t$ independent of $r$. With a kernel of radius $D$, the minimum width for constant total variation error is, up to polynomial factors,
\[
   \big[\Pp\{\Bin(r k_t,1/2)\le D\}\big]^{-1}.
\]
The theorem allows arbitrary computation between batches, all partial assignments including those impossible under the source, and all single-site predictions in one call. The lower bound uses progressive simulation \cite{kou}. The upper bound uses a covering of the binary cube and the dependence of the response magnitude on agreement with the training input.

\smallhead{Interpretation.}
In a version with auxiliary mask positions, even the complete tables of predictions agree up to a separate permutation of the input alphabet at each vertex. Thus all matrix flattenings across those modes have identical singular values. A sampler needs a way to name the entries that will reveal an answer.

We first use a structured learner to separate the graph calculation
from statistical fitting. It receives a product feature within each
pair and has one distinct informative training input per head.
Section~\ref{sec:raw} removes both restrictions by solving a different
population regression on individual raw tokens. The hypothesis class,
mask coverage and measurement rule still matter. An exact positive
kernel tail can make all signs readable at once. Neither fit by itself
predicts how a neural denoiser will extrapolate.

\smallhead{Scope of the comparisons.}
The raw-token theorem concerns the noiseless source. The tensor and
replica results use their stated structured features. Equal loss under
an exchangeable mask law means equality between designs and does not
assert small loss under that law. Throughout, $\log$ denotes a natural
logarithm unless a base is indicated.

\section{A matched family of training experiments}\label{sec:fit}
Let $G$ be any directed graph with vertices $\vset=[d]$, $d\ge2$, no loops, and parent sets $P_v\subseteq\vset\setminus\{v\}$. Cycles are allowed. Each vertex has $r$ units, indexed by $i=(v,a)$, $a\in[r]$. Write $M=dr$. Fix unknown $\theta_i\in\{-1,1\}$. For now each unit contains three pairs
\[
       A_i=(U_i,U_i\theta_i),\qquad B_i=(V_i,V_i),\qquad C_i=(W_i,W_i),
\]
where all first members are independent uniform signs. This defines the law $P_\theta$ on $n=6M$ symbols. The copy rules at $B_i,C_i$ are public. Only the signs at $A_i$ are unknown.

\subsection{Training masks}
A pair has state empty $\emp$, singleton $\st$ or full $\ff$ according as zero, one or two of its symbols are visible. We use $T=2d-1$ phases. For each $v$ there is a phase with all $A$ pairs at $v$ singleton, every $A$ in $P_v$ full, and all other $A$ pairs empty. In the last $d-1$ phases, make vertex $u$ full in the first $d-1-\deg^+(u)$ of those phases and empty in the rest. Here $\deg^+(u)$ counts children. In every unit assign the remaining states to $B,C$ in a uniformly random order, and choose the visible side of the singleton uniformly. All these coins are independent across units and phases within an experiment. The test law draws one phase uniformly and fresh coins independently of the word.

Only the singleton phase for a vertex gives its $A$ heads an
informative target. A fully visible $A$ pair can provide context for other heads.
An empty $A$ pair has two fair single-site targets. For instance, with two
vertices and just $1\to2$, the three pairs of vertex states for $A$
are $(\st,\emp),(\ff,\st),(\emp,\ff)$. Removing the arrow changes
the last two to $(\emp,\st),(\ff,\ff)$. Vertex 1 still appears
once in every state, but it is no longer visible when vertex 2
learns its sign.

\begin{lemma}[Matched observations]\label{lem:observations}
Any two such experiments admit a coupling in which each training word has exactly the same multiset of local masked inputs, positions and target values in every named unit. Every view hides $H=3M$ symbols, including $M$ whose partners are observed. The remaining $2M$ have fair single-site conditionals. The minimum average log loss per hidden symbol is $(2/3)\log 2$. Each symbol is visible with probability $1/2$.
\end{lemma}
\begin{proof}
Each vertex is singleton once, full $d-1$ times and empty $d-1$ times. Use the same word and index the two coins within each unit by its $A$ state and occurrence number of that state. This is just a permutation of the independent coins in a unit. Every local view has exactly one pair of each state. The counts follow, and the visibility assertion uses symmetry of the side and the swap. Independence between pairs gives the conditional probabilities.
\end{proof}

Write $X$ for the word, $Z$ for its masked version and $\widehat p_j$ for the reported distribution of hidden symbol $j$. The risk is forward conditional excess in nats,
\begin{equation}\label{eq:risk}
  \risk=\frac1H \E_{X,Z}\sum_{j\ {\rm hidden}}
    \KL(P_\theta(X_j\mid Z)\Vert\widehat p_j(\cdot\mid Z)).
\end{equation}
It concerns fresh masks and words, conditional on a trained model. The $H$ predictions need not be independent under the true posterior. For example, each empty pair contributes only one bit of joint entropy in this noiseless setting.

\subsection{What the learner computes}
Form a vector $s(z)$ of $M$ categorical features, one for each $A$ pair. Its value is $\emp$ or $\st$ in those states and $\ff_+$ or $\ff_-$ when full, according to the product of the observed signs. Thus the features discard singleton orientation and all $B,C$ inputs. For integer $0\le D<M$, let
\begin{equation}\label{eq:kernel}
  K_D(s,s')=f_D(\Ham(s,s')),\qquad
  f_D(a)=\binom{M-a}{M-D}\Big/\binom{M}{M-D}.
\end{equation}
An impossible choice gives zero. This is a classical fixed-order additive kernel \cite{anova} with categorical equality factors. Choose a uniform subset of $M-D$ coordinates and test exact equality there. The mean of the resulting positive semidefinite kernels gives \eqref{eq:kernel}. Its diagonal is one. The sequence $f_D$ decreases strictly through its positive range, is positive at $D$, and vanishes above $D$. A single kernel value can be computed with a count and a binomial ratio.

Each unit has a separate weight $w_i$ in this reproducing kernel Hilbert space, shared across the two orientations. At a hidden $A$ member with visible partner $x$, return signed mean $x\langle w_i,K_{s(z)}\rangle$ where $K_s=K_D(s,\cdot)$. A signed mean $m$ denotes probability $(1+m)/2$ of $+1$. Return zero mean when both are hidden. The public $B,C$ rules copy the partner if present and return zero otherwise. These rules define the whole vector even on contradictory observations. There is no indicator of whether a query is supported.

\begin{proposition}[One fitted example per head]\label{prop:fit}
Train on one word under all $T$ masks. Minimize the sum of half squared errors for the hidden signs using one gradient step of length one from zero and projection of each head onto the closed unit ball. Let $s_v(\theta)$ have $\st$ at $v$, $\ff_{\theta_i}$ throughout $P_v$, and $\emp$ elsewhere. The fitted weights and the population excess are
\[
      w_i=\theta_i K_{s_v(\theta)}\qquad(i=(v,a)),\qquad \risk=0 .
\]
The same weights minimize the empirical loss with minimum norm among minimizers.
\end{proposition}
\begin{proof}
Only one target in the orbit has a nonconstant prediction involving $w_i$. Its response times its partner is $\theta_i$. The negative gradient at zero is $\theta_i K_{s_v(\theta)}$, already of norm one. The interpolation constraint requires inner product $\theta_i$ with a unit vector. Equality in Cauchy--Schwarz gives the minimum norm assertion. Fresh words and coins produce the same feature vector on this phase. Every other hidden prediction is already Bayes optimal.
\end{proof}

The fitted predictor stores only one key per vertex and one coefficient per unit. The full implicit feature dimension need never be allocated. The learner is deliberately structured. The product features, shared orientations and zero initialization
are assumptions of this first learner. We return to the raw-token
question in Section~\ref{sec:raw} and to a dense network trained
with log loss in Section~\ref{sec:net}.

\section{A width law for every round budget}\label{sec:width}

A call submits an arbitrary partial word and receives all hidden single-site probabilities simultaneously. The algorithm knows everything in the experiment except $\theta$, the training examples and the fitted parameters. It may randomize and perform unlimited local computation. Within a round the entire list of partial words must be chosen before any answer in that list is read. Width is the maximum length of such a list. Let $Q_t(\epsilon)$ be the least width permitting, for every $\theta$, an output law within TV distance $\epsilon$ of $P_\theta$ in at most $t$ rounds.

\subsection{A deterministic calculation on the graph}

Suppose the signs at a child are known but a parent is still
unresolved. A correct guess for the remaining parent products
elicits a response at the child whose magnitude can be tested by
changing one guess at a time. This is why each update checks
already recovered children and adds the parents of every eligible
child to the known set.

For integer $k\ge0$ start with $S_0(k)=\varnothing$. Update simultaneously by
\begin{equation}\label{eq:closure}
 S_{j+1}(k)=S_j(k)\ \cup\
   \bigcup_{v:\,|P_v\setminus S_j(k)|\le k}\big(\{v\}\cup P_v\big).
\end{equation}
Test \emph{every} $v$, even one already in $S_j(k)$. The sets increase in $k$ by induction. Set
\[
 k_t=\min\{k:S_t(k)=\vset\},\qquad
 F_D(b)=2^{-b}\sum_{a=0}^{\min(D,b)}\binom ba .
\]
For $t\ge1$, $0\le k_t\le d-1$. The closure can be computed by scanning the parent lists repeatedly. It stabilizes within $d$ iterations. The sufficient statistic for the following bounds is the largest number of unlearned parents one must handle at once under this rule.

\begin{theorem}[Graph, width and depth]\label{thm:width}
For the predictor of Proposition~\ref{prop:fit}, let $1\le t\le d$, $0\le\epsilon<1/2$ and $F=F_D(r k_t)$. Then
\begin{equation}\label{eq:width}
  \frac{1-\epsilon-2^{-r}}{tdF}
       \ \le\ Q_t(\epsilon)\ \le\
     d(1+M)\left\lceil\frac{1+M\log 2}{F}\right\rceil .
\end{equation}
The upper bound generates exactly. In particular, for fixed $\epsilon<1/2$,
$\log_2 Q_t(\epsilon)=-\log_2 F+O(\log n)$ uniformly over the graphs and parameters. For $k_t=0$ the upper bound improves to $d$.
\end{theorem}

For example, at $D=0$ the exponential factor is $2^{r k_t}$. The assertion controls exponential costs and polynomial feasibility. It leaves open the best polynomial factor. It does not identify a unique optimal batch at small sizes.

\subsection{An informative answer also tests its parents}

\begin{lemma}[Single batch]\label{lem:batch}
Suppose the signs in $S$ are known, $v$ is arbitrary and $b=r|P_v\setminus S|$. There is a nonadaptive list of at most
\[
    (1+b)\left\lceil(1+b\log 2)/F_D(b)\right\rceil
\]
words that recovers every sign in $\{v\}\cup P_v$. When $\lfloor b/2\rfloor\le D$, $2(1+b)$ words suffice.
\end{lemma}
\begin{proof}
Set each pair at $v$ to a singleton with visible sign $+1$. Supply all known parent products, and for the $b$ other parent products use a proposed binary vector. A full pair $(1,x)$ supplies product $x$. Keep all remaining $A$ pairs empty. The choices for $B,C$ are irrelevant. If the guess differs from the truth in $a$ places the vector of signed means at $v$ is $\theta_v f_D(a)$.

For each guess include all its one-coordinate flips in the same batch. At a center with a nonzero response, the signs give $\theta_v$. A flip increases the magnitude exactly when the original guess at that coordinate was wrong. This holds even at distance $D$, where an outward flip gives zero. Thus one successful center and its neighbors recover the entire parent vector.

For a fixed truth a uniform center succeeds with probability $F_D(b)$. With $\lceil(1+b\log 2)/F_D(b)\rceil$ independent centers the expected number of uncovered truths is at most $e^{-1}$. Fix a covering list in advance. Alternatively two complementary centers have minimum distance at most $\lfloor b/2\rfloor$ to every truth. For $b=0$ one call suffices.
\end{proof}

A deterministic covering list can be expensive to construct. To avoid preprocessing, for failure probability at most $\eta$ over the whole computation, use $\lceil\log(dt/\eta)/F\rceil$ fresh independent centers per eligible vertex. Conditional on previous success the miss probability is at most $\eta/(dt)$. This gives polynomial local work whenever $1/F$ and $\log(1/\eta)$ are polynomial. The binomial probabilities in \eqref{eq:kernel} have polynomial bit length.

\begin{proof}[Upper bound in Theorem~\ref{thm:width}]
Apply Lemma~\ref{lem:batch} in parallel at all eligible vertices in \eqref{eq:closure}, with $k=k_t$. The relation $b\le r k_t$ gives $F_D(b)\ge F$ by coupling fair coin sums. Each round produces the signs for the next set. Once all signs are known, independently sample the first members and generate all partners. With $k_t=0$ every eligible vertex needs just one call.
\end{proof}

\subsection{A converse for arbitrary adaptive samplers}

\begin{lemma}[Simulated transcript]\label{lem:simulation}
Take $\theta$ uniform. If $k\ge0$ and $u=d-|S_t(k)|>0$, the probability that a width-$Q$ sampler outputs a word with all correct $A$ products is at most
\begin{equation}\label{eq:simulation}
       2^{-ru}+tQd\,F_D\big(r(k+1)\big).
\end{equation}
\end{lemma}
\begin{proof}
Following the progressive simulation method of Kou and Wang \cite[Lemma A.13]{kou}, couple two executions using the same random tape. In simulated round $j$ give the actual answers for every eligible vertex relative to $S_{j-1}(k)$. Return fair answers at all other hidden $A$ positions. Always answer $B,C$ by the public rule. The simulated answers through round $j$ depend only on the tape and signs in $S_j(k)$. This holds because a genuine answer for an eligible $v$ needs only its own signs and those of its parents.

Fix the tape and signs in $S_{j-1}(k)$. Each query in the simulated list for round $j$ is fixed. Any ineligible vertex has at least $r(k+1)$ unknown parent signs. To see a nonzero signed mean at that vertex its key must be within distance $D$ of the feature vector of the query. At each unknown parent coordinate a guessed full product has an independent fair chance of error. A missing or singleton state is always an error and cannot help. Other coordinates can only add mismatches. The probability of a nonzero response at this vertex is at most $F_D(r(k+1))$.

Take the union bound over the simulated lists and vertices. There is no conditioning on the event that previous transcripts agreed. If the transcripts ever differ, the first difference is covered by this union. The simulated output is independent of the remaining $ru$ signs, so its probability of giving every product correctly is at most $2^{-ru}$. Adding the two bounds proves the lemma.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{thm:width}]
For $k_t>0$ apply Lemma~\ref{lem:simulation} with $k=k_t-1$. At least one vertex remains. The event of all correct products has probability one under $P_\theta$, hence must have probability at least $1-\epsilon$ on average under the algorithm. Rearranging gives \eqref{eq:width}. For $k_t=0$ the lower bound follows from the impossibility of width zero, since the target supports are disjoint.
\end{proof}

\section{The same local training data can give three different depths}\label{sec:paths}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
  vert/.style={circle,inner sep=1pt,minimum size=15pt,draw=navy,text=navy,fill=white,font=\scriptsize},
  edge/.style={->,line width=.76pt,color=pine}]
\foreach \x/\head in {1.65/{Short paths},6.4/{One long path},11.25/{Interior cycle}}{
 \node[font=\small\bfseries,text=navy] at (\x,.84) {\head};}
\foreach \i in {1,2,3}{
 \node[vert] (s0\i) at (.25,1.1-1.1*\i) {$s_{\i}$};
 \node[vert] (u0\i) at (1.65,1.1-1.1*\i) {$u_{\i}$};
 \node[vert] (l0\i) at (3.05,1.1-1.1*\i) {$z_{\i}$};
 \node[vert] (s2\i) at (9.65,1.1-1.1*\i) {$s_{\i}$};
 \node[vert] (l2\i) at (10.96,1.1-1.1*\i) {$z_{\i}$};
 \draw[edge] (s0\i)--(u0\i);
 \draw[edge] (u0\i)--(l0\i);
 \draw[edge] (s2\i)--(l2\i);}
\node[vert] (s11) at (4.48,0) {$s_1$};
\foreach \i in {1,2,3}{\node[vert] (u1\i) at (4.48+.96*\i,0) {$u_\i$};}
\node[vert] (l11) at (8.32,0) {$z_1$};
\draw[edge] (s11)--(u11);
\draw[edge] (u11)--(u12);
\draw[edge] (u12)--(u13);
\draw[edge] (u13)--(l11);
\foreach \i in {2,3}{
\node[vert] (s1\i) at (4.48,1.1-1.1*\i) {$s_{\i}$};
\node[vert] (l1\i) at (8.32,1.1-1.1*\i) {$z_{\i}$};
\draw[edge] (s1\i)--(l1\i);}
\node[vert] (u21) at (12.2,0) {$u_1$};
\node[vert] (u22) at (12.85,-1.1) {$u_2$};
\node[vert] (u23) at (12.2,-2.2) {$u_3$};
\draw[edge,color=clay] (u22)--(u21);
\draw[edge,color=clay] (u23)--(u22);
\draw[edge,color=clay] (u21) to[bend right=32] (u23);
\node[font=\small,text=pine] at (1.65,-2.96) {3 rounds};
\node[font=\small,text=pine] at (6.4,-2.96) {5 rounds};
\node[font=\small,text=clay] at (11.25,-2.96) {3 unresolved};
\end{tikzpicture}
\caption{Three mask schedules with the same named in-degrees and out-degrees for $m=3$. An arrow points from a fully visible group to the singleton group in a training phase. The labels below show the outcome of \eqref{eq:closure} at $k=0$. Edges represent training co-occurrences. All groups of the source are independent.}
\label{fig:graphs}
\end{figure}

For $k=0$, \eqref{eq:closure} removes vertices when all their parents have been removed. In an acyclic graph this takes as many rounds as the longest directed path has vertices. A directed cycle stays unresolved. The width theorem explains when this simple process is an accurate account of computation.

\begin{corollary}[Matched paths and cycles]\label{cor:paths}
Let $d=3m$ with $m\ge 2$, $D=0$ and $r/\log d\to\infty$. At any fixed TV tolerance less than $1/2$, there are three experiments with identical local training observations and zero population excess whose depths at polynomial width are respectively $3$, $m+2$, and unbounded by any polynomial. They have identical in-degrees and out-degrees at every named vertex and identical numbers of full, singleton and empty $A$ pairs in each phase.
\end{corollary}
\begin{proof}
Use $m$ sources, $m$ interior vertices and $m$ sinks. Assign each interior vertex one parent and one child, each source one child and each sink one parent. First use $m$ disjoint paths with one interior vertex each. Next place all interiors on one path and use $m-1$ direct source-to-sink edges. Finally use direct edges for all sources and join the interiors in a directed cycle. See Figure~\ref{fig:graphs}. The in-degrees determine the counts in each prediction phase and the out-degrees determine the identical padding.

In each acyclic case the stated number of rounds suffices at width $d$. With fewer rounds some vertex remains at $k=0$. By Lemma~\ref{lem:simulation} success is at most $2^{-r}+tQd\,2^{-r}=o(1)$ for polynomial widths. The same argument applies to the cycle even with polynomially many rounds. In fact one can replace $tQ$ by a cap on total queries in the simulation. Enumerating every $r$-bit parent vector for each non-source suffices in one round in all three graphs.
\end{proof}

For any specified width exponent $a\ge1$, taking $r=\lceil(a+5)\log_2 d\rceil$ suffices for the two acyclic conclusions at width $n^a$, with the long path then requiring $\Theta_a(n/\log n)$ rounds. The cyclic statement for \emph{all} polynomial degrees uses the growing ratio in the corollary. For example, $r=\lceil\log_2^2 d\rceil$ gives a long path of order $n/\log^2 n$. The conclusions are asymptotic. At small $r$ a speculative batch can exhaust all alternatives.

\subsection{Two ways to break the obstruction}
For an edgeless graph, submit one singleton group per query in one batch. A different schedule puts all $A$ pairs in singleton state together once, all full for $d-1$ phases and all empty for $d-1$ phases. This \emph{aligned} schedule still satisfies Lemma~\ref{lem:observations}. It gives every head the same training key, so one call to that common key suffices. It changes the per-phase number of singleton $A$ pairs, unlike the three graphs above.

For every schedule, a unit-local model trained with an additive objective sees the same objective function on a complete orbit, even with shared parameters. With the same initialization, batching by complete orbits and a deterministic optimizer using only the summed gradients, its iterates coincide in exact arithmetic. In particular one scalar coefficient per $A$ pair multiplying its visible partner learns every unknown sign in one step, with the $B,C$ rules kept public. Access to the stored coefficients of Proposition~\ref{prop:fit} would also recover all signs immediately. These controls locate the separation in the combination of a representation, a training design and an access model.

\section{Prediction tensors with identical spectra at every cut}\label{sec:tensor}

Can the entire tensor of responses, considered up to changes of basis within each input group, determine the optimal depth? We give a negative result. We can even match the distribution of the conditional excess under uniform masking at every visible count. This statement concerns equality of these loss distributions. They need not be small except on the chosen training masks.

\smallhead{Why ask about changes of basis?}
Recent work on tensor geometry assigns costs to shared indices under specified tensor operations \cite{etg,alman,feng}. For example, the Euclidean theory prices a common bit by normalized mean width under its hypotheses. Alman et al.\ \cite[p.\,7]{alman} trace the geometric inputs to a squared midpoint inequality attributed to Claude and to the extension and Euclidean results of OpenAI. A shared index can have an intrinsic price even though its coordinate labels are arbitrary. A query algorithm must name the local observations that produce an informative response. We test what is lost by forgetting those names. The argument uses only permutations. It requires no proposed rank exponent or extension of a geometric price law to a new setting.

\subsection{A tagged mask design}
Keep the noiseless source and $D=0$. At each vertex append $h=1+\lceil\log_2 T\rceil$ pairs of fresh mutually independent fair signs, independent also of all other positions. These pairs do not copy. Expose one member per pair. There are $2^{h-1}$ ways to specify this pattern up to complement. Select $T$ different classes as tags. Use the same ordered list of tags at each vertex, first for the $d-1$ occurrences of state $\emp$, then for the singleton phase, then for the $d-1$ occurrences of state $\ff$. Within a state use phase order. Choose either representative of the assigned class with equal probability. All tags, conventions and parent sets are public. The actual complement choices are fresh independent coins per vertex and phase.

Add the tag class to the local feature vector and test equality of the entire feature vector. Ignore the visible auxiliary sign values and the complement choice. A local pattern receives a special invalid feature if a tag pair does not have one member visible, the tag is unassigned, the $r$ units do not agree on the state of $A$, the three pairs of any unit do not have the three different states, or a fully visible $B$ or $C$ disagrees. Otherwise use the tag and the original $A$ features. The $B,C$ rule is public. Hidden auxiliary positions always have mean zero.

The step in Proposition~\ref{prop:fit} and the matching of local observations still hold. The same occurrence index now matches the auxiliary observations too. There are $6dr+2dh$ positions, half visible in each training view. Bayes log loss per hidden symbol is $(2r+h)\log 2/(3r+h)$. Corollary~\ref{cor:both} combines the tags with a noisy source.

For each vertex let $\mathcal Z_u=\{0,-1,1\}^{6r+2h}$ be its raw partial-word alphabet, with 0 denoting a missing value. Write $\mathcal{T}_{G,\theta}(o,z_1,\ldots,z_d)$ for the signed prediction for position $o$, padded with zero when observed. A call gives the entire vector in $o$. The caller already knows which entries are observed. We group modes by vertex, with a separate output mode.

\smallhead{The tag identifies a phase even after the graph changes.}
For a concrete example take $d=2$, $r=1$, $\theta_1=-1$,
$G$ with the single arrow $1\to2$ and $G'$ empty.
At vertex 1, phase 2 uses the full tag (class 3) in $G$
and the empty tag (class 1) in $G'$. Padding uses the reverse
assignment. Phase 1 has the singleton tag (class 2) in both.
The table gives the corresponding transformation at vertex 1.
Zero hides a token. Auxiliary values follow their new tag.
\begin{center}
\small
\begin{tabular}{@{}cccc@{\hspace{1.1em}}c@{\hspace{1.1em}}cccc@{}}
\toprule
\multicolumn{4}{c}{$G$} && \multicolumn{4}{c}{$G'$}\\
\cmidrule(lr){1-4}\cmidrule(lr){6-9}
Tag & $A$ & $B$ & $C$ && Tag & $A$ & $B$ & $C$\\
\midrule
3 & $(+,-)$ & $(+,0)$ & $(0,0)$ & $\mapsto$ &
1 & $(0,0)$ & $(+,0)$ & $(+,+)$\\
3 & $(+,+)$ & $(+,0)$ & $(0,0)$ & $\mapsto$ &
1 & $(0,0)$ & $(+,0)$ & $(+,-)$\\
2 & $(+,0)$ & $(+,+)$ & $(0,0)$ & $\mapsto$ &
2 & $(+,0)$ & $(+,+)$ & $(0,0)$\\
\bottomrule
\end{tabular}
\end{center}
In the first row a correct full $A$ becomes a correct full $C$.
In the second row an inconsistent full pair remains inconsistent.
Both rows preserve the singleton $B$ and its prediction. The last
row leaves the input for vertex 1's own prediction unchanged.

\begin{theorem}[Equivalence under local permutations]\label{thm:tensor}
For any two graphs $G,G'$ on $[d]$ and each fixed $\theta$, there exist permutations $\pi_u$ of $\mathcal Z_u$, each depending only on the public designs and $\theta_u$, such that
\[
 \mathcal{T}_{G,\theta}(o,z_1,\ldots,z_d)=
 \mathcal{T}_{G',\theta}(o,\pi_1 z_1,\ldots,\pi_d z_d)
\]
for every entry. Every corresponding matrix flattening across these modes has the same singular values. Under any exchangeable mask law independent of the data, the two predictors have the same distribution of summed conditional KL on the hidden sites. Theorem~\ref{thm:width} still holds for the tagged models with $D=0$.
\end{theorem}

\begin{proof}
For a fixed $u$, identify each assigned tag for phase $v$ in $G$ with the tag for the same phase in $G'$, including the padding phases. This permutes the tag classes. Change the tag by keeping the complement choice relative to fixed representatives, and moving the visible value of each auxiliary pair to its new visible side. Leave malformed or unused tags and their local inputs untouched. The class for the phase predicting $u$ is the same in both designs.

If the assigned phase changes the state required at $u$, it exchanges full and empty. In every unit of $u$ with exactly one singleton among $B,C$ and one empty and one full pair among the other two, keep the singleton fixed. Move the full pair $(x,y)$ to the empty position as $(x,\theta_i y)$ and empty its previous position. Leave other unit patterns alone. This operation is its own inverse. A correct full $A$ product becomes a correct public copy and conversely. An incorrect product stays incorrect relative to its new pair. Thus the transformation is a permutation even on arbitrary impossible inputs.

For any prediction phase $v$, the tag identifies a disjoint set of local inputs at each $u$. The permutation takes the subset matching the training key there exactly to the matching subset in the other design. A change from full to empty or back preserves the required product test, and no other phase's tag can match. At $u=v$ the raw input is unchanged on the matching tag. Hence the product permutation preserves the activation and the visible partner for every nonzero $A$ prediction. All $B,C$ outputs are preserved because a full pair and an empty pair both have zero padded means, and singletons are untouched. This proves the entrywise identity. A matrix flattening only acquires row and column permutations.

The permutation preserves the number visible, the probability under the source of the specified visible values, and on supported inputs the vector of padded Bayes means. Indeed each exchanged, consistent full pair contributes a factor $1/2$ in either position. The auxiliary signs are independent fair bits. The only changed hidden positions have fair true and reported predictions, or are exchanged with observed positions of padded mean zero. An exchangeable mask law gives equal weight to every mask of the same size. Changing variables by the permutation proves the distributional claim.

Finally, each parent guess in the constructive sampler can be issued with the required public tags, legal local masks and consistent public copies. For simulation, no tag can turn an incorrect parent product into a correct one. Every informative answer still requires all its parent products. The proof of Theorem~\ref{thm:width} therefore applies.
\end{proof}

In fact the permutation class is independent of the sign vector as well. Within a fixed design replace $\theta$ by $\theta'$. In each singleton $A_i$ multiply the visible sign by $\theta_i\theta'_i$, and in each full $A_i$ multiply its second sign by that same factor. The product test is transported exactly and the predicted singleton partner retains its sign. Everything else is unchanged. This is another local permutation preserving all padded outputs and the true probabilities of visible assignments.

The three graphs of Figure~\ref{fig:graphs} can agree on
\emph{every} invariant under separate permutations of the
vertex alphabets, including tensor rank, asymptotic rank and all
grouped cut spectra, while having the depths of
Corollary~\ref{cor:paths}.

The order of quantifiers matters. A permutation can use the unknown signs within its own vertex. A single public translation valid for every $\theta$ would let the two samplers simulate each other. Consequently the equivalence of the realized tensors does not imply equivalence of the two statistical experiments. Low rank alone has long been insufficient for recovery from coordinate samples \cite{completion}. Here even the local permutation class of the entire prediction table discards information relevant to adaptive depth.

\subsection{Which input modes can distinguish the graphs?}\label{sec:tokens}

The grouping and the output convention each matter. If the tensor
has an additional observed flag at every named position, an input
permutation preserving all entries with the output index fixed
must preserve each visible set. For any vertex $v$, choose a valid
input activating an $A$ prediction there. Its full $A$ vertices
are exactly $P_v$. The same prediction can be nonzero on that
visible set under the second design only if the two parent sets
agree. Thus flag-preserving equivalence forces the graphs to agree.

Keep zero padding but split each vertex input into its individual
ternary tokens. Even with the output index fixed at one hidden
$A$ position of $v$, the rank of the unfolding of a single $A$
token at $u\ne v$ against the rest is two if $u\in P_v$ and
one otherwise. In the full state the two nonzero rows have
disjoint supports because the other member determines the first.
In the empty state only the row for zero can contribute. In each
case all the specified rows occur. In particular separate
invertible changes of basis on the input tokens with fixed
output labels cannot hide an edge.

Even the full tensor admits a distinguishing cut without choosing
a particular output. The following calculation uses the three
graphs of Corollary~\ref{cor:paths}, with interior vertices
$u_1,\ldots,u_m$ in that order on the long path and $s_i\to u_i$
on the short paths.

\begin{proposition}[Two individual tokens]\label{prop:tokencut}
Choose a source $s$ and an interior vertex $w$.
Put one $A$ token from each of them on one side of a matrix
flattening, and every other input and the output mode on the other.
For the tagged noiseless tensor its rank is
\[
 \begin{cases}
 6 & s\notin P_w,\\
 8 & s\in P_w,\ r=1,\\
 9 & s\in P_w,\ r\ge2.
 \end{cases}
\]
Consequently the two cuts for $(s_1,u_1)$ and $(s_2,u_2)$
distinguish the three graphs even though every vertex-grouped
cut in Theorem~\ref{thm:tensor} has identical spectra.
\end{proposition}
\begin{proof}
Regard each column as a function of the two displayed tokens.
For one token let $e_0,e_+,e_-$ be its value indicators, and put
\[
 E=\operatorname{span}\{e_0\},\qquad
 F=\operatorname{span}\{e_+,e_-\},\qquad
 S=\begin{cases}
 \operatorname{span}\{e_0,e_+-e_-\}& r=1,\\
 \mathbb R^3 & r\ge2 .
 \end{cases}
\]
For a prediction at $v$, the spans of the local column factors
are $E,F,S$ according as the displayed vertex is empty, full
or the target. The first two follow from the product test.
At the target, predicting the displayed position gives $e_0$
up to sign. Predicting its partner gives $e_+-e_-$ up to sign.
With a second unit, predicting there also permits $e_++e_-$
by keeping the displayed token's partner hidden.
All of these choices are realizable with matching tags and public
copies. The other input positions can satisfy their local tests
independently. Therefore for each target vertex the column span is
the tensor product of the indicated two local spans.

Each of $s,w$ has one child and no vertex has two parents.
Without $s\to w$, their distinct children give $F\otimes E$
and $E\otimes F$. The target $s$ gives $S\otimes E$,
the target $w$ gives $E\otimes S$, and any remaining target
gives $E\otimes E$. The sum has dimension five and equals
$(\mathbb R^3\otimes E)+(E\otimes\mathbb R^3)$.
With $s\to w$ the sum instead is
\[
 (S\otimes E)+(F\otimes S)+(E\otimes F).
\]
Indeed $w$ is the child of $s$, its own child is distinct
from both, and $E\otimes E$ is already included.
The dimension is seven if $r=1$ and nine otherwise, by using
the basis $e_0,e_++e_-,e_+-e_-$. Auxiliary outputs vanish.
Public $B,C$ outputs contribute the constant column, which has
a nonzero component along
$(e_++e_-)\otimes(e_++e_-)$. It adds one dimension whenever
the sum is proper. This gives all three ranks.
\end{proof}

\section{How much does a weak signal cost?}\label{sec:prec}
Consider the ordered graph $P_v=\{1,\ldots,v-1\}$. The closure for $k$ gains $k+1$ vertices per step until completion, so $k_t=\lceil d/t\rceil-1$. Here all inaccessible vertices share the next unknown prefix. This removes the factor $d$ in the union bound and gives a sharp leading constant in one scaling regime.

\begin{proposition}[Ordered masks]\label{prop:ordered}
For $g=1+\lfloor(2D+1)/r\rfloor$, exact sampling takes at most $\lceil d/g\rceil$ rounds of width $2\min(g,d)$. For any positive integer $h$ with $th<d$ the average probability of returning all products correctly in $t$ rounds of width $Q$ is at most
\[
     2^{-r(d-th)}+tQ F_D(rh).
\]
Consequently if $r=o(D)$, $\log n=o(D)$ and $D=o(dr)$, the depth at polynomial width allowing $2d$ calls per round and any fixed error below $1/2$ is $(1+o(1))dr/(2D)$.
\end{proposition}
\begin{proof}
For each of the next $g$ target vertices provide two complementary guesses for all earlier unresolved products in separate queries. There are at most $(g-1)r\le2D+1$ of them. One reply has positive magnitude. Only the target signs are needed. For the converse let simulated round $j$ expose the first $jh$ vertices. A nonzero reply beyond the cutoff requires the query to fit the same $rh$ newly exposed products within distance $D$, regardless of which later vertex answered. The argument of Lemma~\ref{lem:simulation} applies with just one event per word.

For $Q\le n^a$ set $h=\lceil (2D+C(\sqrt{D\log n}+\log n))/r\rceil$. Hoeffding's inequality gives
$F_D(rh)\le \exp(-2(rh/2-D)^2/(rh))$.
Take $C$ large depending on $a$, so $dQF_D(rh)=o(1)$. For any fixed $\delta>0$, $t\le (1-\delta)dr/(2D)$ leaves a positive fraction of the vertices unknown as $n$ grows. This contradicts constant accuracy. The upper bound has the same leading constant.
\end{proof}

\smallhead{Smooth kernels and precision.}
Replace \eqref{eq:kernel} by $K(s,s')=2^{-\Ham(s,s')}$. This is a product of positive semidefinite categorical kernels and a form of exponentiated overlap \cite{wan}. Proposition~\ref{prop:fit} still applies. Exact real probabilities now allow a single all-singleton query, since every head has a strictly positive kernel factor. Suppose instead that each probability is rounded to the closest multiple of $2^{-b}$, $b\ge1$, breaking ties toward $1/2$. At distance $a$ the probability is $(1\pm2^{-a})/2$. For $a\le b-1$ it is represented exactly and for $a\ge b$ it rounds to $1/2$. Therefore the width theorem and Proposition~\ref{prop:ordered} apply with $D=b-1<M$. Their proofs use only strict decrease on the positive part followed by a zero tail. For $b>M$ one call always suffices. This calculation uses a fixed grid on probabilities. It does not model a floating-point logit interface.

Even for the compact kernel, replacing $K_D$ by $(1-\lambda)K_D+\lambda$ for any $0<\lambda\le1$ removes the obstruction under exact reporting. Conversely a positive magnitude inside the compact radius may be as small as $1/\binom M{M-D}$. Nonzero, detectable and numerically stable are different conditions.

\section{Full support with fixed noise in every pair}\label{sec:noisy}
The preceding source has deterministic products. We now give every word positive probability and make every single-site conditional bounded away from zero and one. We retain the graph and allow a logarithmic increase in length. This also makes the statistical price of the representation explicit.

Fix $0<q<1/2$, let $\mu=1-2q$, and replace each unit by an odd number $L$ of independent replicas with the same $\theta_i$. In each pair, independently multiply the second member by a sign that is negative with probability $q$. Thus $n=6ML$ and $H=3ML$. All $A$ replicas of a unit use its phase state. Use independent swaps and side coins per replica. Every hidden symbol with visible partner $x$ has Bayes mean $\mu x$ times its pair's sign. This gives Bayes risk $(2\log 2+h(q))/3$ before subtraction in \eqref{eq:risk}, with $h$ binary entropy in nats.

Use one feature per unit. When all its $A$ replicas are full, record the majority of their products as $\ff_+$ or $\ff_-$. Record $\st$ when every replica is a singleton and $\emp$ when all are empty. Assign every other pattern the same extra category. Share a head across the $L$ replicas and project each weight onto
the radius-$\mu$ ball. For any hidden member, multiply its visible
partner by the head's response if that partner is visible, and
return zero mean otherwise. This also specifies the result for
queries mixing states within a unit. Use the known noisy conditional for $B,C$.

Write $\hs$ for the vector of training majorities and
\[
 p=\Pp\{\Bin(L,q)>L/2\}\le e^{-2L(1/2-q)^2},\qquad
 \beta=1-(1-p)^M\le Mp .
\]
\begin{theorem}[Noisy graph law]\label{thm:noisy}
Starting at zero, one projected step of length one on the \emph{sum} of half squared errors over a single word with all masks and replicas gives
\[
               w_i=\mu\hs_i K_{s_v(\hs)} .
\]
The upper bound in Theorem~\ref{thm:width} attains TV error at most $\beta$ after averaging over training, and gives zero error on a training event of probability $1-\beta$. For $k_t>0$ any width-$Q$ algorithm has worst-case TV error, even after averaging its output law over training, at least
\begin{equation}\label{eq:noisy}
             1-\beta-2^{-r}-tQd F_D(r k_t).
\end{equation}
At $D=0$ its fitted predictor's expected excess is exactly
\begin{equation}\label{eq:exactrisk}
\E_{\rm train}\risk=\frac{1}{3dT}\sum_{v=1}^d
    \big[a_v p C_q+(1-a_v)B_q\big],\qquad
 a_v=\big((1-p)^2+p^2\big)^{r|P_v|},
\end{equation}
where $C_q=\mu\log((1-q)/q)$ and $B_q=\log 2-h(q)$. The three graphs in Corollary~\ref{cor:paths} have identical expected excess.
\end{theorem}
\begin{proof}
The negative gradient for each unit is its training key times the sum of $L$ observed products. Its integer coefficient has absolute value at least one because $L$ is odd. Projection gives the stated weight. Conditional on the training majorities, the oracle is the earlier one with signs $\hs$ and all nonzero means scaled by $\mu$. Arbitrary queries with a mixed state can only increase disagreement at a required full coordinate. The constructive batch can realize any desired full majority by making all replica products agree. Recover $\hs$ and sample the noisy law indexed by $\hs$. This is exact whenever $\hs=\theta$.

For the converse, draw $\theta$ uniformly. Couple $\hs_i=\theta_i E_i$ with independent training error signs $E_i$ of negative probability $p$. In the simulation reveal the true signs and the corresponding errors on the closure. Unresolved training majorities are still independent and uniform. The same discrepancy bound therefore applies. Decode the output word by taking a majority per unit. A simulated output independent of any one unresolved vertex's true signs gets all true signs right with probability at most $2^{-r}$. A genuine draw from $P_\theta$ gets them all right with probability $1-\beta$. Comparing the probabilities of this event yields \eqref{eq:noisy}.

For the risk, training and independent test majorities agree on a given parent coordinate with probability $(1-p)^2+p^2$. All these agreements are independent and independent of the target's training error because there are no self-loops. For $D=0$ a key mismatch gives a fair output, at KL cost $B_q$. A matching key with incorrect target sign gives cost $C_q$. There are $rL$ relevant terms in phase $v$ and no excess in the padding. Division by $HT$ gives \eqref{eq:exactrisk}.
\end{proof}

\begin{corollary}[Conditional guarantee]\label{cor:full}
For $D=0$, fixed $q$ and any fixed $c>0$, one can take odd $L=O_{q,c}(\log M)$ so that with probability at least $1-M^{-c}$ each of the three fitted models has $n\risk\le M^{-c}$. On that event the risks are equal. For $r/\log d\to\infty$ their polynomial-width depths at constant accuracy remain those of Corollary~\ref{cor:paths}.
\end{corollary}
\begin{proof}
Use the same word for the three models. On the event $\hs=\theta$, the excess in every prediction phase is due solely to test parent errors. The exact expression is \eqref{eq:exactrisk} with the first term deleted and $a_v=(1-p)^{r|P_v|}$. It depends only on the in-degrees, and $\risk\le Mp B_q$. The claim follows by making $p$ a sufficiently small inverse power of $M$. The event has the same probability for every $\theta$. Conditional on it, the predictor is a fixed function of $\theta$ and the simulation proof applies with no training errors. The output majority test still loses at most $\beta$ on genuine draws. Finally $n=6ML$ is polynomial in $M$.
\end{proof}

Full support here refers to \emph{symbol values}. The law of the training masks remains sparse. The result neither requires nor implies high accuracy at every mask size. Pooling across $L$ copies is a specified part of the representation. The learned predictor is not required to be compatible with a common joint law.

\subsection{Combining the tensor symmetry with full support}
The symmetry of Section~\ref{sec:tensor} is compatible with noise. The following version uses the same auxiliary pairs per vertex as in that section. It slightly changes the swap coins of the replica design. This combines the two conclusions in a single experiment.

\begin{corollary}[Full-support predictors in one permutation class]\label{cor:both}
Fix $q\in(0,1/2)$, $D=0$, and use $h$ tag pairs at each vertex. There is a coupled training event of probability $(1-p)^{3M}$ on which, simultaneously for the three graphs of Corollary~\ref{cor:paths},
\begin{enumerate}
\item the full prediction tensors are related by the local permutations of Theorem~\ref{thm:tensor}, and the distributions of summed conditional KL agree under every exchangeable mask law independent of the data,
\item the risk on the respective training mask laws equals
\[
          \risk=\frac{ML}{T(3ML+dh)}\,\big[1-(1-p)^M\big]B_q,
\]
\item the depths at fixed error and polynomial width have the separation of Corollary~\ref{cor:paths} when $r/\log d\to\infty$ and $L$ is an odd integer of order $\log M$ with sufficiently large leading constant.
\end{enumerate}
The event probability approaches one and $n\risk$ can be made smaller than any prescribed inverse power of $M$ by increasing the constant in $L$.
\end{corollary}
\begin{proof}
Use one swap of $B,C$ per unit and phase, shared across its replicas, retaining independent singleton sides. A legal local key requires a common state for all copies of each pair, one pair in each state per unit, and a common $A$ state at a vertex. In the tagged design replace every full product test by a majority product test. Specifically the feature records full $A$ majorities and sends a local input to the invalid category if a full $B$ or $C$ majority is negative. It never tests $A$ against an unknown parameter. The tag definition and all auxiliary positions stay unchanged.

Require the training majorities for \emph{all} $3M$ replicated pairs to be correct. The probability is as stated by independence. On the event every fitted head has the prescribed key and coefficient $\mu\theta_i$. At test time each prediction phase has exactly $M$ full replicated pairs. All must have the required majority to activate that vertex. The probability that at least one fails is $\beta$. A failure changes the $rL$ hidden singleton $A$ predictions in that phase to fair. The padding contributes zero excess. This proves the formula.

Use the permutation of Theorem~\ref{thm:tensor} on the tags. Where the required state switches, exchange a full and empty pair as before if all replicas of the unit have the same relevant roles, and otherwise leave that unit unchanged. For a moved full pair multiply its second sign by $\theta_i$ in every replica. This preserves its error relative to the prescribed product in each replica, and thus its majority test and probability. All other cases in the earlier proof remain valid. To change the underlying sign vector one can also perform the separate sign change replica by replica. The algorithm can realize any guessed majority with a legal mask. A nonzero signed mean at a hidden $A$ position still requires every product specified by the parent set to be guessed at the majority level. Conditional on the training event the simulation and the output test of Theorem~\ref{thm:noisy} apply. The event has equal probability for every parameter, so the conditional prior stays uniform. The length $n=6ML+2dh$ is polynomial in $M$. The exponential tail for $p$ gives the final claim.
\end{proof}

\section{What coherence would change}\label{sec:coherence}
Call a predictor coherent if a single law $Q$ induces all returned conditionals on contexts of positive $Q$ probability. Even on the sparse masks there is a useful boundary. If $P_\theta$ has full support and the coherent predictor has exactly zero excess, every testable conditional given a fixed allowed visible set must agree with the true one on $Q$-positive contexts. For each hidden partner with a singleton input, its conditional only depends on that partner. Average under $Q$ over the other visible entries to recover the same conditional given the partner alone. For each pair we can use both orientations. In the noisy example the transition probabilities are strictly positive, so both values of each partner have positive $Q$ mass. One parallel batch of isolated queries then recovers all signs.

\subsection{Approximate agreement needs control of the context law}
Suppose the conditional output for a target, on the training distribution of its visible context, has expected excess KL at most $\delta$. If the law of that context under a proposed coherent model $Q$ is absolutely continuous with density at most $C$ relative to the training law, averaging over the $Q$ contexts costs at most $\sqrt{C\delta/2}$ in mean absolute probability error. Indeed apply Pinsker pointwise and Jensen under the changed measure. To use the estimate for one prescribed visible partner value, impose the density bound and the loss bound on contexts conditional on that value. Coherence then identifies the averaged answer with the isolated conditional, since the true partner law is independent of the exterior context. For a bit-flip rate $q<1/2$ the sign is identified whenever this error is less than $1/2-q$. Conditioning on a rare event must be charged in either the density ratio or the loss budget.

The supplement \emph{Sparse-Coherence} exhibits the opposite behavior without such a bound. At every fixed $0<q<1/2$ a complete directed mask design admits a positive coherent table with exponentially small total excess on its sparse training distribution, but sampling the source can require exponentially many exact queries, including adaptive ones. In that construction the table is prescribed. It is not a claim about the output of the projected kernel step. The query target is the source law, distinct from the law that generates the reported conditionals.
\subsection{When every visible count is tested}

Exact agreement on sparse masks uses a conditional averaging
identity under $Q$. With nonzero error the visible contexts can
have very different probabilities under $P$ and $Q$. We first
ask what follows when accuracy is measured across all visible
counts. The following result allows arbitrary finite independent
blocks, with two known candidate laws for each. It uses a
permutation average of the likelihood chain rule
\cite{moreno,aharoni}. The predictor need only report the
single-site conditionals of one joint law.

\begin{proposition}[All-count coherence]\label{prop:coherence}
Suppose $P$ is a product of $J$ independent blocks on finite alphabets, with one of two given candidate laws in each block. Allow exact evaluation of those laws and arbitrary local computation. A coherent predictor is queried on single-site conditionals. Let $R_*$ be either the maximum average excess over visible counts $s=0,\ldots,n-1$ or the supremum over common independent reveal probabilities $p\in[0,1]$. At each count the target is uniform and the subset of other positions uniform at that count. Values come from $P$. If $R_*<\infty$, one round with at most $J$ calls suffices for TV error at most
\[
                         4\sqrt{JnR_*}.
\]
\end{proposition}
\begin{proof}
Let $D_s$ be the expected conditional KL at count $s$. Finiteness implies $P\ll Q$. Indeed start from the empty prefix in any permutation. A positive $P$-probability extension of a $Q$-positive prefix must have positive $Q$ probability by the finite loss at that step. The KL chain rule averaged over permutations gives
\[
          \KL(P\Vert Q)=\sum_{s=0}^{n-1}D_s\le nR_* .
\]
For the common-rate version integrate over uniform $p$, since the resulting count is uniform. For each block $j$ put $D^{(j)}=\KL(P_j\Vert Q_j)$ for the two marginals of the true and predictor laws. Marginalization gives $\sum_jD^{(j)}\le J\KL(P\Vert Q)$. We require no independence under $Q$.

We now give a one-query decision rule for each block. Use $H^2(A,B)=\sum_x(\sqrt{A(x)}-\sqrt{B(x)})^2$. For either candidate of a block, fix an order and write $a_h(z)$ for prefix probabilities and $u_h(z)$ for the next conditional, $h=0,1$. Draw a prefix, including its length, with weight
\[
             \min(a_0(z),a_1(z)) H^2(u_0(z),u_1(z)).
\]
Ignore zero weights and skip identical candidates. The weight sum $Z$ is at least $H^2(A_0,A_1)/4$ for the two block laws $A_0,A_1$. To see this, use an equal prior and follow the posterior probability $\pi$ of candidate zero. At a shared prefix the expected squared increment is
\[
  \pi^2(1-\pi)^2\sum_x (u_0(x)-u_1(x))^2/
                 (\pi u_0(x)+(1-\pi)u_1(x))
      \le \pi(1-\pi)H^2(u_0,u_1),
\]
omitting zero denominators. This follows by Cauchy--Schwarz on the two square roots. Multiplying by the mixture prefix probability bounds the contribution by half the weight. Summing gives the final posterior variance, which is $\tfrac18\sum_x(A_0(x)-A_1(x))^2/(A_0(x)+A_1(x))\ge H^2(A_0,A_1)/8$.

Ask at that prefix with every exterior site hidden and choose the closer conditional in Hellinger distance. A wrong choice costs conditional KL at least $H^2(u_0,u_1)/4$ by the triangle inequality and $H^2\le\KL$. Coherence makes this a conditional of $Q_j$. Summing with prefix weights and applying the block chain rule bounds the error probability $e_j$ by $e_j Z\le4D^{(j)}$. Draw from the selected candidates independently. Squared Hellinger distance is subadditive on products and convex under mixing of the second law, so the squared output TV is at most $16\sum_jD^{(j)}$.
\end{proof}

Since $J\le n$, at excess $n^{-100}$ the upper bound is at most
$4n^{-49}$. The factor $J$ in the marginalization step can be
necessary. For $J$ one-bit blocks, take $P$ concentrated on
the all-zero string and $Q$ uniform on the all-zero and all-one
strings. Each marginal divergence and the joint divergence are
$\log2$. This example concerns the intermediate inequality and
gives no optimality claim for the sampler's bound.

The fitted model can violate coherence. Take $d=2$, $r=1$,
$D=0$ and the arrow $1\to2$. Given only the first token at
vertex 1, its $A$ partner is predicted deterministically. Under
any inducing $Q$ this would force their product to equal
$\theta_1$ almost surely. Some extension showing one $A$ token
at vertex 2 must then have positive $Q$ probability. At every
such extension the key at vertex 1 fails and the same partner
is predicted fairly, a contradiction. Empirical inconsistencies
of masked language models are documented in \cite{young}. They
do not establish the specific behavior used in our lower bound.

\subsection{A different training law}
For $n$ tokens arranged in public noiseless pairs, let $L_s(F)$ sum the conditional KL errors of a fixed predictor $F$ over all targets, averaging each error over a uniformly random reveal rate for the other sites and source words with signs $s$. This is $n$ times per-target excess. No coherence is required.
\begin{proposition}[Two indistinguishable targets]
For any distinct sign vectors $s,u$, the minimum over tables $F$ of $\max\{L_s(F),L_u(F)\}$ is $\log 2$.
\end{proposition}
\begin{proof}
Averaging over a uniform order of the sites gives exactly the loss just defined. For a fixed order, multiply the reported next-token conditionals to obtain a joint law $Q$ for that order. The sum along the order is then $\KL(P_s\Vert Q)$ under the first source and $\KL(P_u\Vert Q)$ under the second. With $M=(P_s+P_u)/2$ their mean is $\log 2+\KL(M\Vert Q)$ by disjoint support. Infinite divergences cause no difficulty. Use the conditionals of $M$ on its positive contexts for equality simultaneously in all orders.
\end{proof}
A common table forces worst-case sampling error at least $1/2$ by the triangle inequality. Below this threshold, the accompanying \emph{Threshold} supplement studies the cost of finding which target fits. For fixed $t$, its polynomial-width threshold is $O(n^{-1/t}\log n)$ total excess for $t$ rounds, with constants allowed to depend on $t$ and the error criterion. If the reveal law includes the uniform-rate law with weight $\alpha>0$, nonnegativity bounds the uniform-rate loss by the mixture loss divided by $\alpha$. This gives a sufficient conversion only. The other component can itself be informative.

\section{Fitting directly on individual tokens}\label{sec:raw}

Does the graph law depend on supplying products or tying the two
outputs of a pair? Return to the noiseless, untagged design of
Section~\ref{sec:fit}. We now change both the input representation
and the training objective. This section uses the \emph{population}
loss. We give a finite-data implementation below and explain why
simply training on a short unaugmented list can give a different fit.

Let $Y\in\{0,-1,1\}^{2M}$ be the raw masked $A$ positions, with
missing values represented by zero. Fit a separate function $g_j$
at each of those $2M$ positions by minimizing
\[
       \E\big[\ind_{\{Y_j=0\}}(X_j-g_j(Y))^2\big]
\]
in a common scalar reproducing kernel Hilbert space, choosing the
minimum-norm minimizer. Use $g_j$ itself as the signed mean.
The $B,C$ outputs retain the public copy rule. The two kernels are
\begin{align}
 K_D^{\rm raw}(y,y')&=[z^D]\prod_{l=1}^{2M}
        (z+\ind_{\{y_l=y'_l\}}),&&0\le D<M,\label{eq:rawK}\\
 K_\lambda^{\rm raw}(y,y')&=\lambda^{\Ham(y,y')},
              &&0<\lambda\le 1/2.\label{eq:rawG}
\end{align}
The first is the unnormalized categorical additive kernel of order
$2M-D$, now on individual positions. The second is Gaussian on
concatenated one-hot tokens, where squared Euclidean distance is
twice Hamming distance. Both compare corresponding ternary tokens.
The kernels receive no pairing, product or graph. The two
orientations have independent weights.

\begin{theorem}[Raw-token fit]\label{thm:raw}
Both population solutions have $\risk=0$ and have valid signed
means on every partial word. The additive solution obeys
Theorem~\ref{thm:width} with the same $D$, including arbitrary
queries. With exact probabilities the Gaussian solution permits
one-query recovery on every graph.
\end{theorem}

\subsection{The signed average that solves all the normal equations}

Fix a position $j$ in $A_i$ at vertex $v$. Condition training on
phase $v$ and $j$ hidden, and call this law $\mathcal L_j$.
Define
\[
    b_j(y)=\E_{\mathcal L_j}\big[X_j K(Y,y)\big].
\]
We will show that $g_j=b_j/c_j$ for a positive constant $c_j$.
There are $2\cdot 4^{r-1}2^{p_v}$ different masked $A$ inputs in
this average, with $p_v=r|P_v|$. Contributions of both signs
appear.

First use the polynomial before coefficient extraction in
\eqref{eq:rawK}. At a query hiding $j$, the target pair contributes
zero if its partner is also hidden. If the partner is visible with
sign $x$, the contribution from the pair and label is
\[
 (1+z)\E[\theta_i U(z+\ind_{\{U=x\}})]
       =\tfrac12\theta_i x(1+z),
\]
where $U$ denotes the fair sign of the training partner. Other
pairs contribute independent factors. In the table, a full query
at a full training pair is marked $+$ when its product is correct
and $-$ otherwise.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Training & Query $\emp$ & Query $\st$ & Query $\ff_+$ & Query $\ff_-$\\
\midrule
$\emp$ & $(1+z)^2$ & $z+z^2$ & $z^2$ & $z^2$\\
$\st$ & $z+z^2$ & $\tfrac14+\tfrac34 z+z^2$ & $\tfrac12 z+z^2$ & $\tfrac12 z+z^2$\\
$\ff$ & $z^2$ & $\tfrac12 z+z^2$ & $\tfrac12+z+z^2$ & $z+z^2$\\
\bottomrule
\end{tabular}
\end{center}
For example a correct full pair matches either both training
tokens or neither. A wrong full pair always matches exactly one.
The singleton row averages the four equally likely sides and signs.
These factors arise from averaging the raw kernel.

Put
\[
 G(z)=\tfrac12+z+z^2,\qquad W(z)=z+z^2,\qquad
 R_v(z)=(1+z)^{2(M-r-p_v)+1}(\tfrac14+\tfrac34 z+z^2)^{r-1}.
\]
Use $\A(P)=[z^D]P(z)$ for the additive fit. For the Gaussian fit
take $\A(P)=(1-\lambda)^{2M}P(\lambda/(1-\lambda))$, since
each equality then contributes one and each mismatch $\lambda$.
On $\mathcal L_j$ we obtain $b_j(Y)=c_jX_j$ with
\[
                  c_j=\tfrac12\A(R_vG^{p_v})>0.
\]
Indeed the polynomial is positive in every degree from zero to
$2M-1$. In every other phase hiding $j$ the partner is hidden
and both $b_j$ and the true conditional mean vanish.
Thus $b_j/c_j$ attains the Bayes squared loss everywhere on the
training support. Any other minimizer agrees there and differs by
a function orthogonal to every section in $b_j$. Pythagoras
proves the minimum-norm claim. This also proves $\risk=0$.
The contraction can be computed in $O(M(D+1))$ operations per
output by truncating products, or $O(M)$ for the Gaussian
substitution. Fixed rational parameters give polynomial bit length.

\subsection{Every partial word is controlled}

Use the probes of Lemma~\ref{lem:batch} with visible $+1$ at the
target and a full guess at each parent pair. If $a$ guesses are
wrong, the response vector at $v$ is $\theta_v h_v(a)$, with
\begin{equation}\label{eq:rawsignal}
 h_v(a)=\frac{\A(R_vG^{p_v-a}W^a)}{\A(R_vG^{p_v})},
                 \qquad 0\le a\le p_v .
\end{equation}
All hidden means at $v$ depend on unknown signs only at $v$ and
its parents, even on inconsistent queries.

\begin{lemma}\label{lem:rawbound}
For an arbitrary query count an incomplete parent pair as wrong.
If there are $a$ wrong parent pairs, every hidden $A$ mean at $v$
has magnitude at most $h_v(a)$. In both fits $h_v(0)=1$ and
$h_v(a+1)\le(4/5)h_v(a)$ whenever $a<p_v$.
For the additive fit $h_v(a)>0$ exactly for $a\le D$.
For the Gaussian fit
\[
             h_v(a)=\left(\frac{2\lambda}{1+\lambda^2}\right)^a .
\]
\end{lemma}
\begin{proof}
For the Gaussian fit a full training pair gives factors
$(1+\lambda^2)/2$, $\lambda$, $\lambda(1+\lambda)/2$,
$\lambda^2$ at correct full, incorrect full, singleton and
empty queries respectively. For a singleton training pair
other than the target, a singleton query gives
$(1+\lambda+2\lambda^2)/4$. This dominates both alternatives
$\lambda$ and $\lambda(1+\lambda)/2$ because
$(1-\lambda)(1-2\lambda)\ge0$. An empty training pair is
maximized by an empty query. The assertions follow.

For the additive kernel, each table entry and $1+z$ has
nonnegative coefficients $c_j$ such that $c_j/\binom Nj$ is
nondecreasing in $j$, where $N$ is its degree. Products preserve
this property. Partition a set into blocks of the factor degrees
and take a uniform subset of size $j$. The product's normalized
coefficient is the expected product of the factors' normalized
coefficients at their block counts. Coupling all subset sizes by
prefixes of a random permutation proves monotonicity.

Remove a nontarget pair factor and suppress the target sign and
constant. The remaining polynomial has degree $2M-3$. Consequently
$c_D\ge c_{D-1}\ge c_{D-2}\ge0$, taking negative indices as
zero, because $D\le M-1$. Replacing an empty query by a singleton
at a singleton training pair changes the factor by $(1-z)/4$.
It increases the coefficient weakly by $(c_D-c_{D-1})/4$.
All other comparisons in the claimed bound hold coefficientwise.
Replacing a correct parent guess by a wrong one changes
$\tfrac12 c_D+c_{D-1}+c_{D-2}$ to $c_{D-1}+c_{D-2}$, at most
four fifths of the original. Finally the numerator in
\eqref{eq:rawsignal} has positive coefficients in exactly
the degrees from $a$ to $2M-1$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:raw}]
No clipping is needed by Lemma~\ref{lem:rawbound}. For the
additive fit, the covering probes recover signs and their parents
by strict decrease through the positive range. In the simulated
transcript every ineligible response requires at most $D$ wrong
parent guesses. These are precisely the two facts needed in
Lemmas~\ref{lem:batch} and~\ref{lem:simulation}. For the Gaussian
fit, expose a $+1$ singleton in every pair of $A$. All factors
in the product after removing $\theta_i$ are positive, giving
each sign in the same exact call.
\end{proof}

\subsection{What finite data suffice?}

Suppose the $A$ positions are designated but their pairing and
vertex assignments can be hidden from the learner. Supply $N$
independent complete labelled words and one list of all masked
views. The learner knows the noiseless independent-pair model
and how singleton sides are randomized. Identify each column
of $N$ signs with its negative by making its first sign positive.
Both members of a true pair have the same representative. The
$M$ latent representatives are iid uniform on $2^{N-1}$ patterns.
If all observed classes have size two, pairing is recovered
exactly. Failure is detectable and has probability at most
$M(M-1)2^{-N}$ by a union bound. Continuing until success takes
$O(\log M)$ words in expectation by summing this tail.

The masks now identify the singleton phase of each pair and all
the states in it. From one complete word, flip each recovered
pair jointly by an independent fair sign. Average over those
flips, all singleton sides and the supplied list of phases. This
gives the exact training distribution on $A$, even conditional
on the recovered data. The polynomial computation above implements
the fit on this augmented distribution. With public pairing
a single labelled word suffices. The efficient augmentation
procedure uses the source promise and explicitly recovers the
matching. Its kernel remains a function of raw tokens.

Ordinary empirical fitting on $L$ unaugmented examples can fail.
For the compact kernel the minimum-norm empirical fit lies in
the span of the training sections for the output in question.
It vanishes outside their radius-$D$ Hamming balls. On a fresh
draw from $\mathcal L_j$, each of the $r+p_v$ independent nonempty
pairs matches any fixed training input with probability at most
one half. The probability of hitting any of the balls is at most
$L F_D(r+p_v)$. Even after clipping, the conditional KL excess
at this output and phase is therefore at least
\[
                     (1-LF_D(r+p_v))_+\log 2.
\]
Its contribution to \eqref{eq:risk} has the additional factor
$1/(2TH)$. In particular the population theorem does not assert
generalization of an empirical fit on a short list of examples.

\smallhead{A limit of the raw-input result.}
Allowing additional inputs can change a sampled response.
For instance include all $6M$ tokens in the Gaussian kernel
at $\lambda=1/2$, still fitting only $A$ and using the public
copy rule for $B,C$. Clip the fitted means to $[-1,1]$ after
regression. Conditional on a training phase, each unit contributes
an additional factor averaging the two assignments of states to
$B,C$. On supported inputs that factor is constant within the
phase by symmetry of the swap, sides and signs. Thus the signed
average proof still holds with each extra factor normalized by
its value on support.

Use the probes in \eqref{eq:rawsignal}, with consistent auxiliary
inputs matching the phase except at every parent unit. There
$B,C$ should be empty and singleton in either order. Leave
\emph{both} empty. The auxiliary factor changes from
$((1+\lambda+2\lambda^2)/4+\lambda^2)/2=3/8$ to
$\lambda=1/2$. Even a wrong parent guess therefore multiplies
the total magnitude by $(4/3)(4/5)=16/15>1$. After clipping,
the target sign is deterministic. One batch of $d$ calls now
recovers all signs even from sampled predictions. The earlier
theorem concerns raw $A$ inputs, with no implication for the
tagged tensor equivalence or the noisy-replica fit.

\section{Reading a weak score with finite measurement noise}\label{sec:measurement}
An exact positive tail and a noisy report give distinct experiments. Consider one target sign $s\in\{-1,1\}$, one fixed unknown key $a$ in a finite set $A$, and nonnegative known magnitudes $g_a(z)$ for probes $z$. A call reports either a Gaussian of mean $s g_a(z)$ and variance $\sigma^2>0$ or a sign of mean $s g_a(z)$ with $0\le g_a(z)\le1$. Use $\sigma=1$ in the sign case. Reports are fresh given the fixed parameters and probes. The decoder sees just this scalar per call. Define
\[
 h_a(z)=\min\{1,g_a(z)^2/\sigma^2\}.
\]
Suppose some key prior $\pi$ and probe design $\nu$ satisfy $\sup_z\E_\pi h_a(z)\le D$ and $\inf_a\E_\nu h_a(z)\ge D$ for $D>0$. These conditions hold by the finite minimax theorem when the probe set is finite.
\begin{proposition}[Scalar noisy measurements]
For sign error at most $1/4$, any adaptive procedure needs $\Omega(1/D)$ calls. One parallel batch of $\lceil C\log(4|A|)/D\rceil$ calls suffices for an absolute $C$.
\end{proposition}
\begin{proof}
Compare the experiment under independent fair $s$ and $a\sim\pi$ with a null experiment reporting mean zero. Include the hidden pair in both probability spaces, keeping it unavailable to the policy. Under the null, each chosen probe is independent of the pair. In an intermediate experiment replace any mean of magnitude greater than $\sigma/2$ by zero. The divergence from the null to the intermediate transcript for $N$ calls is at most $CND$ by the chain rule. For the sign channel the single-call divergence is $-\log(1-g^2)/2$ at a retained magnitude $g$, and for the Gaussian it is $g^2/(2\sigma^2)$. Under the null the chance of encountering any replaced mean is at most $4ND$. Under the intermediate law it is at most $4ND+\sqrt{CND/2}$ by Pinsker. Couple the two non-null procedures until that first encounter. Thus the true and null success probabilities differ by at most $4ND+2\sqrt{CND/2}$. Null success is $1/2$.

For the upper bound use independent probes from $\nu$ and maximum likelihood over $(s,a)$. For any opposite sign with any key, the two means differ by at least the true magnitude. The Gaussian affinity is at most $\exp(-g^2/(8\sigma^2))$. For sign outputs the total variation distance is at least $g/2$, so one minus affinity is at least $g^2/8$. Averaging with the observed probe gives affinity at most $1-cD$ in both cases. Affinities multiply. The probability that an opposite-sign candidate likelihood matches or exceeds the true likelihood is at most this product for each candidate, and the union bound suffices.
\end{proof}
For a binary model with signed probability mean $s f$, a Gaussian measurement of the finite log odds uses $g=\log((1+f)/(1-f))$ for $0\le f<1$. On a Hamming cube with $b$ unknown key bits, a distance profile $f(l)$ and all full guesses, uniform keys and guesses give
\[
 D=2^{-b}\sum_{l=0}^b\binom bl \min\{1,g(l)^2/\sigma^2\}.
\]
For example, for $f(l)=2^{-l}$ in the sampled-sign model, or
in the Gaussian signed-mean model with $\sigma=1$, the binomial
theorem gives $D=(5/8)^b$. The scalar lower bound is then of order
$(8/5)^b$, and the parallel upper bound is within a factor $O(b+1)$.
For $f(l)=\alpha 2^{-l}$ with fixed $0<\alpha<1$, finite log odds
satisfy $2f\le g\le 2f/(1-\alpha^2)$. At fixed positive Gaussian
scale this gives the same exponential rate. The case $\alpha=1$
has infinite log odds on a perfect match and requires a separate
reporting convention.

The Gaussian upper bound also holds for conditionally independent
centered sub-Gaussian errors of variance proxy $\sigma^2$ about
the stated means. Use least squares over the candidate vectors of
means. For a wrong vector differing by $u$ from the true one,
winning requires the noise inner product with $u$ to be at least
$\|u\|_2^2/2$. The exponential moment bound gives probability at
most $\exp(-\|u\|_2^2/(8\sigma^2))$. Averaging over the design and
summing over opposite signs proceeds as before. The matching lower
bound holds in the worst case over this noise class because it
includes Gaussian errors. It need not hold for every individual
noise law in the class.

The formula also allows arbitrary probes if none improves the prior average. One must check that hypothesis for each feature map. Here only a single target sign is recovered. Joint word access and graph recovery need separate arguments.

\smallhead{Several contexts.}
The \emph{Readout} supplement handles fresh joint reports in a finite experiment equivariant under sign translations. For the one-key sign model with $f(0)=1$, $f\ge0$ and $f(l+1)\le(1-\kappa)f(l)$, the controlling moment is $\E f(\Bin(rk_t,1/2))^2$. The width is inverse in this moment up to factors in the graph size, the depth, the required accuracy and $\kappa^{-1}$. Unreversed positive mixtures use one closure rule per key, with an additional inverse-square dependence on minimum weight. Signed combinations may cancel and reveal only a product. The simple closure then need not apply. Correlations from a common random key shared across a word also change the measurement model. The stochastic result assumes fresh responses given a fixed fitted table. A variance proxy alone does not give the Gaussian converse.

\section{Numerical and combinatorial checks}\label{sec:checks}
The replication package separates the learned kernel, the combinatorial decoder, two hand-specified conditional tables and the neural experiment. The checks described in this section ran on CPU. These checks test formulas and implementations. The lower bounds come from the proofs.

\smallhead{Learning from actual mask orbits.}
The script \emph{graph.py} draws signed words, constructs the masked tensors, forms gradients from target and partner values and computes the projected dual coefficients. It checks equality of the sorted local views, of per-phase counts, and of the padding across the three graphs. At $m=8$, $r=8$, $L=17$, $q=0.15$ there were 153,408 replica-level local views per graph. At $D=0$ the decoder recovered all trained signs in three or ten rounds for the two acyclic graphs. It recovered 16 of 24 vertices on the cyclic graph. At $D=4$ the complementary batches finished all three in one round. In a smaller run with $L=7$ one trained sign was wrong. The decoder recovered the trained sign wherever it could read that vertex. It had no access to the correct sign.

\smallhead{Exhaustive checks of parent recovery.}
For $d\le4$, $r\in\{1,2\}$ and $0\le D<M$, an independent implementation verified 236,402 local configurations satisfying the two-center condition of Lemma~\ref{lem:batch}. The count includes arbitrary subsets of known parent bits. Of these, 53,490 use only whole known vertices. It also found 17,048 configurations where both centers gave zero but a flipped neighbor gave a positive magnitude. This has a simple explanation. If a center at distance greater than $D$ has a positive neighbor, it is at distance $D+1$. Exactly the flips correcting a mismatch are positive. Thus the same batch works whenever $\lfloor b/2\rfloor\le D+1$. The bound in the lemma is sufficient.

The closure checks span 49,755 graph, group-size and radius choices. For example, take $r=2$, $D=1$ and parent lists $\varnothing,\varnothing,\{1,2\},\{3\}$. Waiting for every parent takes three rounds. With threshold $k=1$, retaining only eligible targets takes two. Keeping inferred parents takes one, since probing vertex 4 also reveals 3. The exact scores were checked on all 256 sign assignments. The package also contains a six-vertex example where a known target must be revisited for the stated closure rule to finish.

\begin{table}[t]
\centering
\small
\caption{Noisy pairs with $d=12$, $r=8$, $q=0.15$, $D=0$. The exact expectation is common to the three degree-matched graphs. The estimate uses the short paths with 100,000 independent training and test draws per row, sampled via the sufficient binomial counts. The last column is the probability of no sign errors during fitting.}
\label{tab:noise}
\begin{tabular}{rrrrr}
\toprule
$L$ & $\E\risk$ & Estimate (standard error) & $n\E\risk$ & $(1-p)^{96}$\\
\midrule
1  & $3.412\,10^{-3}$ & $(3.412\pm0.001)\,10^{-3}$ & 1.965 & 0.00000017\\
5  & $1.266\,10^{-3}$ & $(1.264\pm0.002)\,10^{-3}$ & 3.645 & 0.075069\\
9  & $3.184\,10^{-4}$ & $(3.194\pm0.011)\,10^{-4}$ & 1.651 & 0.581655\\
17 & $1.748\,10^{-5}$ & $(1.760\pm0.027)\,10^{-5}$ & 0.171 & 0.972070\\
33 & $5.992\,10^{-8}$ & $(5.099\pm1.456)\,10^{-8}$ & 0.00114 & 0.999903\\
65 & $9.154\,10^{-13}$ & no errors seen & $3.43\,10^{-8}$ & $>0.999999$\\
\bottomrule
\end{tabular}
\end{table}

\smallhead{Tensor symmetry.}
The independent \emph{tagcheck} implementation builds a bijection on active sets and extends it by closing paths on unused inputs. For $d=2$, $r=1$ it checks every one of 531,441 ternary words at each vertex for the empty graph versus a two-cycle. The local integer Gram matrices agree exactly, giving identical spectra for all three grouped cuts. This check concerns padded outputs only. A second script, \emph{transport.py}, implements the explicit transformation in the proof, including noisy replicas, changes of sign vector and malformed masks. Across 24,576 paired queries the inverse, activity indicators, fitted and Bayes means, visible counts and likelihood factors all matched. The code represents the auxiliary patterns by their classes and keeps auxiliary values implicit.

\smallhead{Individual-token cuts and raw fits.}
The independent script \emph{two\_token\_rank.py} enumerates
the untagged local positions for each matched tag. A mismatched
tag gives a zero column for the target. At $r=1,2$ it checks
every local ternary assignment and sign vector. Exact matrix
ranks agree for all 834 source--interior cuts in the three
graphs with $2\le m\le7$. For $m=3$, $r=2$, the two ranks
in Proposition~\ref{prop:tokencut} are $(9,9)$ for the short
paths, $(9,6)$ for the long path and $(6,6)$ for the cycle.

The script \emph{check\_raw.py} solves Gram systems by exact
integer elimination using the actual hidden training targets.
It enumerates every loop-free graph at $(d,r)=(2,1),(3,1),(2,2)$,
one fixed sign vector per graph, all $0\le D<M$ and Gaussian
parameters $1/2$ and $1/4$. Over 2,176 solves and 888,192 hidden
queries, all predictions equal the contracted formulas.
The script also checks the magnitude bound on every such query,
the collision probability on 74,924 column arrays and the
auxiliary-input factors on 5,103 assignments. The Gram solves
use the $2M$ raw $A$ inputs.

\smallhead{Rare errors and precision.}
Table~\ref{tab:noise} gives both per-symbol and total expected excess. The latter initially rises as we add replicas. For $L=65$ the simulation misses the rare errors, so the exact expression matters. For a different check, set $d=128$, $r=256$ in Proposition~\ref{prop:ordered} and use width 256. At $b=32,129,257,513$ binary fractional bits, the complementary scheme uses $128,64,43,26$ rounds respectively. In one fewer round, taking $h=g$ gives log-base-two union terms at most $-108,-86,-53,-28$ respectively, plus the separate residual guessing term in the proposition. At $b=225$ this particular test is vacuous. We include every tested precision in \emph{precision.csv}.

\smallhead{Separate table checks.}
For $d=2,r=1$ we verified 221,184 single-site posterior probabilities by enumerating words, masks and parameters. The supplementary \emph{couplecheck} directory uses an ordered table that only tests earlier products. It is less restrictive outside training than the fitted $D=0$ kernel. Its speculative sampling trials should not be confused with kernel or network measurements.

\section{Does a dense network learn the same obstruction?}\label{sec:net}
The theorem by itself gives little reason to expect a dense network to extrapolate like a high-order kernel. We therefore ran a small test in which the network receives raw masked words and no feature indicating the pairs. We tested the ordered graph of Section~\ref{sec:prec} and the aligned alternative in Section~\ref{sec:paths}. The decoder retains the public pair information in both cases. The tests are exploratory, with a second set of decoders added after inspecting the first results.

\smallhead{Matched training.}
Use $d=4$, $r=3$, $q=0$, $L=1$ and 72 positions. Each update draws 32 words and uses every one of their seven views for 8,064 hidden targets. Coupling preserves every local view as in Lemma~\ref{lem:observations}. We train fully connected networks of widths 128 and 24 with a single ReLU hidden layer, signed inputs with zero for hidden symbols, and binary cross-entropy on all hidden sites. Initialization, fresh words, local masks and optimizer settings agree within each of 16 paired seeds. Adam uses learning rate $0.003$, moments $0.9,0.999$ and numerical offset $10^{-8}$. We record steps 64, 256, 1,024 and 2,048. For the risk, use 1,024 fresh words per seed and integrate the posterior loss of fair symbols exactly.

\smallhead{Reading out a candidate.}
Multiply the logit for each hidden $A$ member by its visible partner. Use the sign of this score, or of its average across views, to estimate the unknown product. Ties favor $+1$. Generate a new word with fresh first members and the estimated products. The output law is a mixture over product choices. Since their supports are disjoint, its TV error is exactly the probability that at least one estimate is wrong. This is a candidate-assisted sampler, with no claim that the network can generate unaided.

\begin{table}[t]
\centering
\small
\caption{Width 128 after 256 updates. Mean TV over 16 fits per schedule. Calls count complete input words, while scores count individual logits used by the decision rule. The first three rows use 4,096 trials per fit. The repeated batch uses 128 independent panels per fit. The isolated rule is deterministic for a given fit.}
\label{tab:network}
\begin{tabular}{lrrrrr}
\toprule
& & & & \multicolumn{2}{c}{Training masks}\\
\cmidrule(lr){5-6}
Decoder & Rounds & Calls & Scores & Aligned & Ordered\\
\midrule
All singleton $A$ pairs & 1 & 1 &12 & .4890 & .4188\\
Sequential prefix &4&4&12& .4681 & .3612\\
Independent prefix guesses &1&4&12& .5504 & .4554\\
\midrule
Four independent aligned inputs &1&4&48& .0103 & .0063\\
Isolated partners, both signs &1&48&48& .0000 & .0000\\
\bottomrule
\end{tabular}
\end{table}

\smallhead{A misleading first comparison.}
Give the network one aligned input, four successive ordered inputs filled using earlier estimates, or four simultaneous ordered inputs with fresh fair guesses for all unresolved products. Table~\ref{tab:network} shows the results. For the two training schedules the mean excess on their own masks was $0.07130$ and $0.07089$ nats. Ordered training improved the sequential sampler by $0.10692$ (paired standard error $0.00326$) and the aligned sampler by $0.07019$ ($0.00349$). For the ordered fits the sequential sampler beat prefix guessing by $0.09421$ ($0.00473$). This might suggest that adaptive querying was important.

\smallhead{Stronger one-round controls.}
Four independent aligned inputs instead allow every input to vote on every sign. At the same four network evaluations, this lowers TV by $0.45782$ ($0.00989$) and $0.35481$ ($0.01048$) relative to the sequential sampler. All 16 paired seeds improved in each case. The method uses four times as many scores. Another batch isolates each partner, trying both sides and both signs, averaging the four signed scores. These single-visible-symbol inputs never occurred in training. This readout recovered every sign on every width-128 fit at all four checkpoints, including step 64 when the original one-input sampler had mean TV above $0.97$ under both schedules. At 2,048 updates all three original width-128 decoders also saw no failures in 65,536 trials per cell. These zeros do not establish a population guarantee.

\smallhead{More training could hurt the smaller model.}
With width 24, isolation recovered every sign at 256 and 1,024 updates under either schedule. At 2,048 updates it failed on 11 of 16 aligned fits and 3 of 16 ordered fits. The own-mask excesses were then $0.05198$ and $0.05097$ nats. Averaging 192 aligned inputs gave estimated TV $0.9956$ and $0.8672$. This does not exclude a better decoder or a much larger batch. Twelve unknown products are evaluated jointly, so even moderate individual errors can result in high TV.

The follow-up regenerated the original fits and matched 35 recorded metrics at all 256 seed, width, schedule and checkpoint combinations. Checks include finite differences for 12 parameters and a known linear predictor with an offset. Uncertainty above uses the standard deviation of within-seed differences divided by four, without a correction for multiple comparisons. The raw seed records, both rounds of evaluation and the less favorable outcomes are included. We find no persistent neural depth separation here.

\subsection{A transformer without supplied products}
A second check used a bidirectional transformer with two blocks, four heads, width 96 and 194,113 parameters. The inputs were 72 ternary symbols including masks. The network had learned positions and no supplied partner links or products. Six paired seeds shared initialization, words and local mask multisets across the ordered and aligned arms. A third arm sampled the visible count uniformly from 0 through 71 and averaged over hidden sites. It has a different distribution of informative targets. We used 2,048 AdamW updates and four checkpoints in each of 18 primary fits. The unit of replication is a training seed. Each randomized policy used 256 trials per fit. Deterministic probes returned one recovery event per fit.

\begin{center}
\small
\begin{tabular}{lrr}
\toprule
Four-call policy & Ordered & Uniform count\\
\midrule
Successive guesses & .005859 & .048828\\
Simultaneous random parents & .006510 & .048828\\
Simultaneous voting & .009766 & .027995\\
Both sides and signs & .000000 & 1.000000\\
Correct parents supplied & .005859 & .048828\\
\bottomrule
\end{tabular}\\[3pt]
\parbox{.94\linewidth}{\small\textbf{Exact recovery of all twelve signs at 2,048 updates.}
The final row is a diagnostic with privileged inputs. The uniform-count arm is a positive control and changes the training law.}
\end{center}
The prespecified ordered comparison used the strongest mean among the three unassisted parallel alternatives. Successive guesses minus voting was $-0.003906$ with paired standard error $0.004279$. This misses the required $0.10$ advantage. The standard error describes dispersion after selecting the comparator. The correct-parent result and nonzero training error preclude attributing the failure specifically to adaptation.

An exploratory extension trained twelve fits with the same nominal seeds through 8,192 updates. On ordered masks the mean was $0.007161$ for successive guesses, $0.007813$ for simultaneous random parents and $0.007161$ with correct parents. The deterministic 48-call isolation result changed on two of the overlapping 2,048-update fits. Seed labels alone did not give deterministic GPU replay. The extension is a follow-up on the same design. It provides no independent confirmation of an adaptive advantage.

\section{Prior work and limits of the claim}

\smallhead{Masks, objectives and deployment.}
Gautam et al.\ \cite{gautam} compared mask laws including observations restricted to a Markov blanket. Shih et al.\ \cite{mac} derived mask frequencies from inference. Zhu et al.\ \cite{zhu} distinguish invariant Bayes rules from properties of fitted minimizers under mask shift. Huang and Mirzasoleiman \cite{huang} analyze informative masks for parity, Alimaskina et al.\ \cite{tax} compare real and shuffled token groups, and Sheriff \cite{sheriff} relates conditional mixing, fitted denoisers and parallel generation. These precedents preclude a general claim to have introduced mask design or matched training experiments. Here the matched object is the entire local training multiset, and a graph of \emph{exterior} observations controls the query cost for a specified fitted model.

\smallhead{Parallel sampling and probing.}
Kou and Wang \cite{kou} give the central lower-bound technique of testing previous blocks while exposing the simulated transcript a few blocks at a time. Tyagi \cite{gaussian} distinguishes exact and regression-accurate Gaussian score queries. Chen and Wang \cite{chen} study hidden windows of masked prediction and query lower bounds. Kawata et al.\ \cite{kawata} study discovery of hidden source structure via counterfactual probes. Ringel et al.\ \cite{ringel} plan parallel decoding using estimated dependencies. Perturbed masking also has direct antecedents in language-model analysis \cite{wu}. In the present case all source dependencies are public and local. The mask graph is public too. It is the reported function that limits access to the unknown signs. The graph bound tests a specified fitted predictor under sparse mask
coverage. A worst-case analysis over predictors satisfying a dense
coverage loss constraint answers a different question.

\smallhead{Extrapolation.}
The kernels are standard \cite{anova,wan}. Lippl and Stachenfeld \cite{lippl} describe reliance on familiar conjunctions in compositional generalization. Our use of this phenomenon is to quantify the best possible parallel readout, including queries never used during fitting. The covering bound, elementary posterior identities and projection step are established techniques. Exact augmentation and averaging over symmetries have precedents in
kernel methods \cite{mei,soleymani} and equivariant denoising
\cite{tong}. Here the signed average solves a particular population
regression. The comparison across all partial words is essential,
since a decoder need not ever submit an input seen during training.
The graph law, its raw-token realization and the tensor comparison
use the hypotheses of Theorems~\ref{thm:width}, \ref{thm:raw}
and~\ref{thm:tensor}, respectively.

\smallhead{What remains open.}
Theorem~\ref{thm:raw} uses source-specific augmentation in its finite implementation. Can an ordinary fit to a polynomial list of unaugmented words retain a separation at low population excess? The two neural controls give reasons for caution. For several signed training patterns per head, the subspace approach in the readout supplement does not provide a general efficient graph calculation. The effect of context shift on sparse fitted predictors and the exact transition for mixtures of mask laws remain open. Counting oracle calls does not resolve practical decoding latency.

\end{document}